%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\kiwirunningheads
\kiwititle{Discrete slicing in every codimension}{The order of the discrete slicing constant in every codimension}
\kiwiauthor
\date{January 3, 2027}
\begin{document}
\begin{abstract}
Let $K$ be an origin-symmetric convex body in dimension $n$ whose
points in a full lattice span the ambient space. For $1\le j<n$, a central
lattice section of codimension $j$ contains at least a fraction
$(Cnv)^{-j}$ of these points, where $v$ is the $n$th root of the volume
in lattice units. The dependence on dimension is sharp up to an absolute
factor per direction. The initial products of the polar successive
minima bound the probability that a random normal is redundant and
control the cost of successive restrictions when the volume is large.
\end{abstract}
\maketitle

\section{The cost of several sections}
For a full lattice $\Lambda$ in $\mathbb R^n$, write $G_\Lambda(A)=\#(A\cap\Lambda)$.
A lattice subspace is a linear subspace spanned by lattice vectors.
How many lattice points of a body can be retained if we impose $j$
independent homogeneous linear equations? The normalization of the
volume matters even for the second equation. For example, take
$[-1,1]\times[-L,L]^{n-1}$ in the standard lattice. Cutting away the
short coordinate changes the volume radius from $2L^{(n-1)/n}$ to
$2L$. Iterating a bound involving the current volume radius can
therefore lose an unbounded factor. Iteration with the number of
points in place of volume avoids this loss when the covering radius
is bounded. The difficulty remains at moderate volume.

\begin{theorem}\label{main}
Let $K=-K$ be a convex body in $\mathbb R^n$, $n\ge2$, and suppose
$K\cap\Lambda$ spans $\mathbb R^n$. Put
$v=(\operatorname{vol}_n(K)/\det\Lambda)^{1/n}$.
For $1\le j<n$ there is a lattice subspace $H$ of dimension $n-j$
such that
\[
 G_\Lambda(K)\le (Cnv)^j G_\Lambda(K\cap H),\qquad C=6\cdot 2^{16}.\tag{1}
\]
Let $D_{n,j}$ be the least $D$ such that
$G_\Lambda(K)\le D v^j\max_H G_\Lambda(K\cap H)$ for all such
$K,\Lambda$, with $H$ as above. Then
$(n/(2e))^j\le D_{n,j}\le (Cn)^j$.
\end{theorem}

For the lower bound take the standard crosspolytope in $\mathbb Z^n$.
Its volume is $2^n/n!$ and its lattice points are the origin and the
$2n$ signed basis vectors. At most $2(n-j)+1$ lie in a subspace of
dimension $n-j$. Even discarding the gain from the ratio of counts
gives $D_{n,j}\ge((n!)^{1/n}/2)^j$, as required.

\paragraph{Prior results.}
Koldobsky asked whether the coefficient for $j=1$ could depend only
on $n$ \cite[p.~2]{AHZ}. Alexander, Henk and Zvavitch
\cite[Theorems 8 and 9 and Remark 2]{AHZ} obtained $C_0^n n^j$
and, for unconditional bodies, $(C_0 n)^j$. Regev~\cite[p.~1]{Regev}
recorded linear growth in the hyperplane case as open. His random
normal gives it for volumes up to $A^{n^2}$ in lattice units, with
a constant depending on $A>1$. Freyer and Henk~\cite[Theorem 1.1 and
Corollary 1.2]{FH} treated every section dimension $k$ using
$G_\Lambda(K)^{k/n}$ for bodies with centroid zero. They obtained
$O(n^3\log^2 n)$ for hyperplanes and suggested linear growth.

Fang~\cite{Fang} gave the sharp order for $j=1$ on 27 November 2026.
For one restriction, estimates (6)--(9) below and their proofs already
appear in~\cite[Lemmas 2 and 3 and Section 3]{Fang}.
The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/814e223b457a0cc274027677b2d252663a9d1fd0/results/discrete-geometry-and-tilings/r193-sharp-discrete-slicing/PROOF.md}{14 December archive text}
already treats every $j$. Freyer and van Hintum~\cite[Corollary 3]{FvH}
also prove the linear hyperplane bound. Their Theorem~2 gives
$O(\sqrt n)$ at volume at least $8^{n^2}$ in
lattice units. Sharpness in Theorem~\ref{main} concerns all volumes
together. Wang~\cite[Corollary 4]{Wang} also obtains linear order
for hyperplanes and, by iteration, $(C_1 n^2)^j$ for general $j$
in our volume normalization.

The key to the moderate-volume case is (4), which loses an exponential
factor only once and lets each new normal avoid the entire previous
span. At large volume a short deduction is possible. The hyperplane
bound in count normalization~\cite[Corollary 4]{FvH} retains at least
$G^{(d-1)/d}/(C_2d)$ of the $G$ points in dimension $d$. Iteration gives, as in~\cite[(21)]{Wang},
\[
G_\Lambda(K)\le(C_2n)^j G_\Lambda(K)^{j/n}G_\Lambda(K\cap H).
\]
In the large-volume case of Section~4, (4) and (7) give covering
radius below one. Thus (8) bounds $G_\Lambda(K)^{j/n}$ by $(2v)^j$.
We give a direct proof there to retain the explicit constant in (1),
controlling the product of successive widths by the initial minima.

Numbering in references to preprints follows the cited arXiv versions
and, for Fang, the November text. The concluding case split in
Fang's proof appears in Section~4 of version~2.

\input{sections}
\section*{Declarations}
\declaration{Formal verification and availability}
The Lean proof of Theorem~\ref{main} (R193 in~\cite{Archive}) establishes both bounds on
the same infimum for arbitrary full lattices. It uses ports of
\href{https://github.com/hojonathanho/isoperimetric/tree/29768f8beeaf17295cdf3853d37da35d7e2b0a5f}{Jonathan Ho's Brunn--Minkowski proof}
and \href{https://github.com/openai/math/tree/3344da59991ed94f9ba711217b29c1d760badfa6/lean/OAI/Geometry/PolarProducts}{OpenAI's polar-product formalization}
to supply the geometric estimates. The accompanying package contains 56 Lean files
and the third-party notices. The separate centroid-zero extension
in the archive lies outside the stated theorem and its formal verification.

\kiwideclarations{Archive}{the two bounds in Theorem~\ref{main}}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}

\end{document}

%% file: sections.tex
\section{The initial products of the polar minima}

The reduction through (3) follows Alexander, Henk and
Zvavitch~\cite[proof of Theorem 8]{AHZ}. Apply a linear change of coordinates to take \(\Lambda=\mathbb Z^n\),
without changing \(v\). Set \(T=nv\) and let \(a_1\le\cdots\le a_n\) be
the successive minima of \[
 K^\circ=\{u:h_K(u)\le1\},\qquad h_K(u)=\max_{x\in K}u\cdot x.
\] Every \(a_i\ge1\) since each nonzero integer functional is nonzero on some
lattice point of \(K\), and we have symmetry. By Minkowski's second
theorem and Kuperberg's reverse volume-product bound (see
\cite[(2.1), (2.3)]{FH}), \[
 \prod_{i=1}^n a_i\le\frac{2^n}{\operatorname{vol}(K^\circ)}
 \le (2/\pi)^n n!\operatorname{vol}(K)\le T^n. \tag{2}
\] Thus \(T\ge1\). Write \(k=n-j\) and \(P=\prod_{i\le j}a_i\le T^j\),
by monotonicity of the geometric means of the initial products.

Independent integer normals attaining the first \(j\) minima take at
most \(\prod_{i\le j}(2\lfloor a_i\rfloor+1)\le3^jP\) joint values on
\(K\cap\mathbb Z^n\). Let \(H\) be their common kernel. Each nonempty
fiber of lattice points is contained in a coset of the rank-\(k\)
lattice \(\Gamma=H\cap\mathbb Z^n\). Partition this coset modulo
\(2\Gamma\) into at most \(2^k\) classes, as in the discrete Brunn
inequality~\cite[Lemma 1.3]{FH22}. Within one class choose a point \(x_0\) of the fiber and
map each point \(x\) of that class in the fiber to \((x-x_0)/2\). This
gives an injection into \(K\cap\Gamma\) by symmetry and convexity. Hence
\[
 G_{\mathbb Z^n}(K)\le 2^k3^jP\,G_{\mathbb Z^n}(K\cap H). \tag{3}
\] This suffices if \(j\ge n/2\) or \(P\le 2^{-n}T^j\). We may therefore
assume \[
 j<n/2,\qquad P>2^{-n} T^j.
\] For \(1\le r\le j\) put \(B_r=\prod_{i\le r}(a_i/T)\). By (2) and the
ordering, the geometric mean from \(r+1\) to \(j\) is at most that from
\(r+1\) to \(n\) when \(r<j\). Thus \[
 2^{-n}<B_j\le B_r (1/B_r)^{(j-r)/(n-r)}
       =B_r^{(n-j)/(n-r)}.
\] It follows, also for \(r=j\), that \[
      \prod_{i\le r}a_i\ \ge\ 4^{-n} T^r\qquad (0\le r\le j). \tag{4}
\] This controls every short initial product with just one exponential
loss. We can now use that reserve either to count redundant normals
or to guarantee a large initial width.

\section{Avoiding a prescribed span}

Suppose \(j<n/2\), \(P>2^{-n}T^j\) and \(T\le16^n\). Let \(D=2^{16}\), \(R=D T\), and \[
 S=RK^\circ\cap\mathbb Z^n,\qquad N=|S|.
\] A translate of \((R/2)K^\circ\) contains at least its volume in
lattice points by averaging over a unit cell. Subtracting one of them
embeds those points into \(S\). Therefore \[
 N\ge (R/2)^n\operatorname{vol}(K^\circ)\ge D^n
\] by the same volume-product bound as in (2).

\begin{lemma} If \(W\) is a lattice subspace of dimension
\(r<j\), then \[
 |2RK^\circ\cap W\cap\mathbb Z^n|\le
 \prod_{i=1}^r\max(1,8R/a_i)\le 4^n(8D)^r. \tag{5}
\]
\end{lemma}
\begin{proof}
For the first bound, let \(\Gamma=W\cap\mathbb Z^n\) and refine
residue classes of our finite set modulo \(2^\ell\Gamma\) to classes
modulo \(2^{\ell+1}\Gamma\), starting at \(\ell=0\). Within a current
class, subtract a fixed member and divide by \(2^\ell\). The differences
lie in \((4R/2^\ell)K^\circ\cap\Gamma\), whose span has dimension at
most \(\#\{i\le r:a_i\le4R/2^\ell\}\). A rank-\(s\) group has at most
\(2^s\) images modulo \(2\Gamma\) since the image factors through its
own quotient by doubles. Hence each current class has at most \(2^s\)
children with \(s\) bounded by the indicated dimension. Eventually all
points are separated. Each index with \(a_i\le4R\) contributes a factor
\(2^{1+\lfloor\log_2(4R/a_i)\rfloor}\le8R/a_i\), and the others
contribute one. The second bound uses (4) for the initial segment with
\(a_i\le8R\).
\end{proof}

Take independent uniform \(U,V\) in \(S\). For each
\(x\in K\cap\mathbb Z^n\) the integer \(U\cdot x\) has at most
\(2\lfloor R\rfloor+1\) possible values. Cauchy--Schwarz gives \[
 \mathbb P\big((U-V)\cdot x=0\big)\ge\frac1{2\lfloor R\rfloor+1}
 \ge \frac1{3R}.
\] On the other hand, conditionally on \(U\), (5) bounds the number of
\(V\) for which \(U-V\in W\). Since \(r\le j-1\le n/2-1\), \[
 \mathbb P(U-V\in W)
 \le\frac{4^n(8D)^r}{D^n}
 \le\frac1{8D}\left(\frac{4\sqrt8}{\sqrt{D}}\right)^n
 \le\frac1{8D\,16^n}\le\frac1{8R}.
\] This includes the diagonal event \(U=V\) even for \(W=\{0\}\).
Consequently each \(x\) has probability at least \(1/(6R)\) of being
annihilated by \(U-V\) with \(U-V\notin W\).

Start with \(W=\{0\}\). Sum this last probability over the lattice
points of \(K\cap W^\perp\). Some difference outside \(W\) annihilates
at least a \(1/(6R)\) fraction of those points. Add it to the span \(W\)
and repeat. After \(j\) steps the orthogonal complement is a lattice
\(k\)-plane satisfying (1). The argument never assumes that the
surviving points span their current subspace.

\section{Successive restrictions at large volume}

Keep \(j<n/2\), \(P>2^{-n}T^j\) and now take \(T>16^n\).
The estimates (6) and (7) are Fang's Lemmas 2 and 3~\cite{Fang}.
We record elementary facts for an origin-symmetric convex body \(A\) in
a \(d\)-dimensional Euclidean space and a full lattice \(\Delta\) in
that space. Put \(h=\min_{0\ne u\in\Delta^\star}h_A(u)\), where
\(\Delta^\star\) is the dual lattice. Take a minimizing \(u\),
necessarily primitive. Set \(E=u^\perp\), \(\Gamma=E\cap\Delta\),
\(A'=A\cap E\).

For \(d\ge2\) the minimum in the restricted space satisfies \[
 \min_{0\ne w\in\Gamma^\star}h_{A'}(w)\ge h/2. \tag{6}
\] In fact \(\Gamma^\star\) is the orthogonal projection of
\(\Delta^\star\). To see this, extend a basis of \(\Gamma\) by an element of
\(\Delta\) pairing to one with \(u\), then extend any integer
homomorphism on \(\Gamma\) to this basis. For a nonzero \(w\) take a
lift \(z\in\Delta^\star\). The identity \[
 h_{A'}(w)=\inf_{t\in\mathbb R} h_A(z+tu)
\] is the norm-preserving extension theorem for the functional \(w\) on
the subspace, with the norm having unit ball \(A\). For any \(t\),
rounding it to a nearest integer \(q\) gives \[
 h\le h_A(z+qu)\le h_A(z+tu)+h/2
\] because \(z+qu\) projects to the nonzero \(w\). This proves (6).

In particular the covering radius \(\mu(A,\Delta)\), the least \(\mu\)
with \(\Delta+\mu A\) equal to the space, satisfies \[
 \mu(A,\Delta)\le\frac{2^d-1}{2h}. \tag{7}
\] The one-dimensional formula is immediate. In general move a target
point to the nearest integer level of the functional \(u\) at cost at
most \(1/(2h)\) in the norm of \(A\), using a vector of \(A\) attaining
\(h\). This level contains a lattice point by primitivity. Subtract it,
then use induction with \(A'\) and \(\Gamma\). By (6) the extra cost is
at most \((2^{d-1}-1)/h\). This elementary exponential estimate suffices
in the present range.

We use the count estimate of Freyer and Lucas \cite[Proposition~1.6]{FL}, in the lattice form of \cite[(2.8)]{FH}. For \(\mu=\mu(A,\Delta)<1\), \[
 (1-\mu)^d\frac{|A|_d}{\det\Delta}
 \le G_\Delta(A)\le
 (1+\mu)^d\frac{|A|_d}{\det\Delta}. \tag{8}
\] Indeed, assign each point to a nearest lattice point in the norm of
\(A\), breaking ties in a translation-invariant order
(e.g.~lexicographic in lattice coordinates). These measurable cells are
translates of one fundamental region contained in \(\mu A\). Cells for
lattice points of \(A\) cover \((1-\mu)A\) and lie in \((1+\mu)A\). Also
\[
 \frac{|A|_d}{\det\Delta}\le
 2h\,\frac{|A'|_{d-1}}{\det\Gamma}. \tag{9}
\] By convexity and symmetry the central section has the largest volume
among parallel sections, by Brunn--Minkowski. Their total thickness is
\(2h/\|u\|_2\). The lattice layers have spacing \(1/\|u\|_2\), hence
\(\det\Gamma=\|u\|_2\det\Delta\), giving (9).

Now suppose \(T>16^n\). By (4) we have \(a_1\ge4^{-n}T>4^n\). Starting
at \((K,\mathbb Z^n)\), take \(j\) successive restrictions as in (6),
always using a shortest dual functional for the current body and
lattice. After \(i\) restrictions let \(h_i\) be the current minimum.
Then \[
 2^{-i}a_1\le h_i\le a_{i+1}\qquad(0\le i\le j).
\] The lower bound follows from (6). For the upper bound, of the first
\(i+1\) independent original dual vectors at least one is nonzero on the
current codimension-\(i\) space. Its restriction is integral on the
current lattice and its support cannot increase.

At each stage (7) gives a covering radius less than \[
 \frac{2^{n-i}}{2\cdot 2^{-i}4^n}=2^{-n-1}\le\frac1{4n}.
\] Multiply (9) over the \(j\) restrictions and use (8) at the initial
and final stages. The resulting central lattice subspace \(H\) satisfies
\[
 \frac{G_{\mathbb Z^n}(K)}{G_{\mathbb Z^n}(K\cap H)}
 \le \frac{(1+1/(4n))^n}{(1-1/(4n))^{n-j}}
       \prod_{i=0}^{j-1}2h_i
 \le 2\cdot 2^j P\le (4T)^j .
\] Here \((1+1/(4n))^n\le e^{1/4}\) and \((1-1/(4n))^{n-j}\ge3/4\). This
proves (1) in the final case and completes the proof.